\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.6cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Fourier spectra of constant-rank submanifolds},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Fourier dimension, Fourier spectrum, constant rank, affine leaves}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Fourier spectra of constant-rank submanifolds]{Fourier spectra of constant-rank submanifolds}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\subjclass[2020]{Primary 42B10; Secondary 28A75, 53A07}
\keywords{Fourier dimension, Fourier spectrum, constant rank, affine leaves}
\begin{document}
\begin{abstract}
For a $C^2$ submanifold of dimension $s$ and constant curvature rank $r$, interpreted either by relative nullity or by the maximal rank of the scalar second fundamental form over normal directions, we prove the upper Fourier spectrum $r+(s-r)\theta$ for every nonzero finite positive Borel measure concentrated on the submanifold and $0\le\theta\le1$. The endpoint energies diverge for $\theta>0$, and paraboloid cylinders attain the entire bound.
\end{abstract}
\maketitle

\section{Introduction}
Pointwise decay of the Fourier transform of a positive measure supplies information about the geometry of its support that is not captured by Hausdorff dimension alone. The interaction between curvature, Fourier decay, and geometric measure theory is developed in Mattila's monograph \cite{Mattila}. For smooth curved hypersurfaces, classical oscillatory-integral estimates quantify decay of localized smooth surface densities; affine directions alter the distribution of frequencies for which stationary-phase cancellation is available. An upper bound on the Fourier dimension of a support is a different problem, since it must control every positive measure on that support, including measures singular with respect to surface area.

Fraser \cite{FourierSpectrum} introduced the Fourier spectrum as a family of dimensions interpolating between the pointwise Fourier endpoint and a weighted integral endpoint related to Hausdorff dimension. This framework permits intermediate questions about both the size of individual Fourier coefficients and the volume of frequency regions on which decay is limited. For constant-rank manifolds, it is natural to ask how the curvature rank and intrinsic dimension constrain this entire family.

Fraser \cite[Section~4.2, equation~(4.2)]{Fraser} conjectures that the Fourier dimension of a bounded $C^2$ constant-rank submanifold is at most its rank. His Theorem~4.3 treats surface measure and Theorem~4.4 gives restrictions on arbitrary measures, including the conjectural bound when $r/2+s<d$ for an $s$-dimensional submanifold of $\mathbb R^d$. Zhu \cite{Zhu} has already established the constant-rank Fourier dimension theorem for smooth hypersurfaces. We remove the dimension restriction for arbitrary codimension and estimate the full Fourier spectrum for every positive measure, using local affine leaves and simultaneous testing of their Fourier phases. In higher codimension the relative-nullity rank and maximal scalar rank give two distinct geometric formulations. Our proof works at \(C^2\) regularity: constant rank gives local affine leaves and a quadratic error in their transverse directions. Positive mass on a graph neighborhood then produces coherent phase tests, and integration over a full set of normal-frequency parameters gives a lower bound on the weighted Fourier energy. Thus the result rules out exponents above the affine line determined by the rank and the manifold dimension and also shows divergence at its positive-parameter endpoint. The paraboloid-cylinder examples identify the sharp line across the entire class, rather than for a particular smooth surface density alone.

For a nonzero finite positive measure \(\mu\) on \(\mathbb R^d\), we define
$\widehat\mu(\zeta)=\int e^{-2\pi i\zeta\cdot z}\,d\mu(z)$.
For $0<\theta\le1$ the Fourier dimension at parameter $\theta$ is the supremum of $\sigma\ge0$ for which
\[
 \int_{\mathbb R^d}|\widehat\mu(\zeta)|^{2/\theta}|\zeta|^{\sigma/\theta-d}\,d\zeta<\infty,
\]
with supremum zero if there is no admissible positive exponent. At \(\theta=0\) we take the supremum of exponents for which $\sup_\zeta |\widehat\mu(\zeta)|^2|\zeta|^\sigma<\infty$. This is the convention of \cite[Section~2.4.1]{Fraser}, denoted $\dim_F^\theta\mu$. The Fourier dimension of a set is the supremum over nonzero positive measures concentrated on it, capped at ambient dimension.

Let $X\subset\mathbb R^d$ be a $C^2$ embedded $s$-dimensional submanifold, $1\le s\le d-1$. We use either of the following hypotheses, separately:
\begin{enumerate}
\item The relative nullity distribution, consisting at $x$ of $h\in T_xX$ for which $\mathrm{II}_x(h,k)=0$ for every $k\in T_xX$, has dimension $s-r$ at every point.
\item The maximal rank of the scalar bilinear forms $\langle n_x,\mathrm{II}_x\rangle$ over all normal vectors $n_x\in N_xX$ is equal to $r$ at every point.
\end{enumerate}
The two ranks coincide on hypersurfaces, but not in general higher codimension. We also allow subsets of such submanifolds, including boundary pieces admitting a local same-rank extension.
\begin{theorem}\label{thm:main}
Under either constant-rank hypothesis, for every nonzero finite positive Borel measure $\mu$ concentrated on $X$ and every $0\le\theta\le1$,
\[
 \dim_F^\theta\mu\le r+(s-r)\theta.
\]
For $0<\theta\le1$ the weighted integral at the displayed exponent diverges. In particular the Fourier dimension of $X$ is at most $r$. The upper line is attained for every $0\le r\le s$ by a smooth compactly supported positive measure on a bounded paraboloid cylinder in $\mathbb R^{s+1}$.
\end{theorem}
Proposition~\ref{prop:density} establishes bounded density for the local rank-\(r\) parameter pushforward of a localized measure when the original measure has critical pointwise Fourier decay.

Section~\ref{sec:leaves} constructs affine leaves and the quadratic tangent approximation, and Section~\ref{sec:plates} constructs uniformly overlapping affine plates for both rank conventions. Section~\ref{sec:fourier} proves the pointwise and integral bounds, including endpoint divergence. Section~\ref{sec:sharp} proves sharpness on paraboloid cylinders; Section~\ref{sec:examples} distinguishes the two curvature ranks.

\section{Affine leaves at $C^2$ regularity}\label{sec:leaves}
Choose local orthogonal coordinates in which the submanifold is the graph $(x,G(x))$, $x\in U\subset\mathbb R^s$, $G:U\to\mathbb R^c$, $c=d-s$. Its normal vectors take the form $(-DG(x)^*\omega,\omega)$ for $\omega\in\mathbb R^c$. Pairing this normal with the second derivative of the immersion gives the bilinear form $D^2(\omega\cdot G)$. Thus the first rank convention is exactly the rank of the derivative of $x\mapsto DG(x)$ and the second is the maximum over $\omega$ of the rank of the corresponding scalar Hessian.
To treat both rank conventions at once, we use a local leaf decomposition for a general \(C^2\) map \(H\) such that the derivative of \(P=DH\) has constant rank \(r\).
\begin{lemma}\label{lem:leaf}
Let $H$ be scalar- or vector-valued $C^2$ on an open subset of $\mathbb R^s$ and suppose $P=DH$ has differential of constant rank $r$. Locally there are $C^1$ coordinates $(u,v)\in\mathbb R^r\times\mathbb R^{s-r}$, with inverse parametrization \(x=\Phi(u,v)=(Z(u,v),v)\), after a coordinate permutation, such that \(P(\Phi(u,v))=P_0(u)\) and \(Z(u,\cdot)\) is affine. On a smaller product box, for each admissible center $u_i$ define the affine map $L_i(x)=z-Z(u_i,v)$ and the affine tangent function $A_i$ to $H$ at the leaf $u=u_i$. Then uniformly on the smaller box,
\begin{equation}\label{eq:affine}
 |L_i(\Phi(u,v))|\asymp|u-u_i|,\qquad
 |H(x)-A_i(x)|\le C|L_i(x)|^2.
\end{equation}
The maps $L_i$ have rank $r$ and uniformly bounded linear parts.
\end{lemma}
\begin{proof}
For $r>0$ select $r$ entries $u$ of the matrix $P$ and $r$ coordinates $z$ of $x$ for which $\partial u/\partial z$ is invertible at the reference point. Keeping the remaining coordinates $v$, the inverse function theorem gives the stated local coordinates on a product box. On a smaller neighborhood the selected minor remains nonzero. Because the selected entries are part of $P$ and both differentials have rank $r$, $\ker DP=\ker Du$. Hence the derivative of $P(\Phi(u,v))$ in $v$ vanishes, making $P=P_0(u)$.

For fixed $u$, $\operatorname{im}DP(x)=\operatorname{im}DP_0(u)$ by the surjectivity of $Du$. Symmetry of second derivatives gives
\[
 \ker DP(x)=\{h:Ah=0\text{ for all }A\in\operatorname{im}DP(x)\}.
\]
Indeed for all $k,h$, $(DP(x)[k])h=D^2H(x)[k,h]=(DP(x)[h])k$. If \(DP(x)[h]=0\), every element of \(\operatorname{im}DP(x)\) annihilates \(h\); conversely, if every element annihilates \(h\), the identity gives \((DP(x)[h])k=0\) for every \(k\), so \(DP(x)[h]=0\). The right side depends only on $u$, so the tangent subspace to a fixed leaf is constant along it. It is a graph over the $v$ coordinates because the leaf parametrization is $(Z(u,v),v)$. Consequently $\partial_v Z$ is constant along the leaf, so $Z$ is affine in $v$ on the product box. Since $DH=P_0(u)$ is constant on the leaf, $H$ agrees there with its affine tangent at any one point. 

Restrict to a smaller compactly contained product box. For $x=\Phi(u,v)$, the point $x'=\Phi(u_i,v)$ is on the center leaf and $x-x'=(L_i(x),0)$. The uniform bound on $\partial_u Z$ gives the upper comparison in \eqref{eq:affine}, and the bounded derivative of the selected entries $u(x)$ gives the lower comparison. Taylor's integral remainder from $x'$ to $x$ gives the quadratic error since $A_i$ is also the affine tangent at $x'$. Shrink the boxes if needed so all these segments stay in a convex coordinate neighborhood of the original domain. The coefficient on $z$ in $L_i$ is the identity. For $r=0$, the derivative $P$ is constant locally and $H$ affine, so one leaf suffices with the empty coordinate $u$. For $r=s$, $v$ is absent and the same inverse-function and Taylor arguments apply.
\end{proof}

\section{Uniform affine plates for the normal parameters}\label{sec:plates}
Choose a local graph of positive $\mu$-mass and a nonnegative fixed ambient smooth compact cutoff $\psi$ supported within the graph neighborhood, with $M_0=\int\psi\,d\mu>0$. Such a choice follows by a countable graph cover and inner regularity; shrink near a support point while retaining positive mass. We use the cutoff as an ambient Fourier test against the original measure.

For the first rank convention apply Lemma~\ref{lem:leaf} with $H=G$. The allowed normal frequencies are \(\mathcal T_R=\{\tau\in\mathbb R^c:R\le|\tau|\le2R\}\).

Under the second convention choose a unit $\omega_0$ achieving the maximum rank at the reference point (a nonzero normal attaining rank $r$ can be rescaled). For $H_\omega=\omega\cdot G$, the selected nonzero $r$-minor of the differential of $DH_\omega$ persists for all $\omega$ in a sufficiently small open spherical cap around $\omega_0$ and $x$ near the reference. The maximal-rank hypothesis prevents any higher rank there. The coordinate inverse in Lemma~\ref{lem:leaf} is uniform in this cap: apply the inverse function theorem to \((\omega,z,v)\mapsto(\omega,u_\omega(z,v),v)\) in local spherical coordinates. This is \(C^1\), with block triangular Jacobian and diagonal blocks \(I,\partial_z u_\omega,I\); the chosen minor is invertible. Its local inverse is \(C^1\) in all variables, so the first derivatives are uniformly bounded on compactly contained boxes; shrink the cap and physical neighborhood so their images lie in an inner product box. The Hessians of \(H_\omega\) are uniformly bounded because they are scalar combinations of the fixed continuous Hessians of \(G\). The derivative and Taylor constants are then uniform on compactly contained boxes and a smaller cap. When $r=0$, every scalar Hessian is zero, and the affine case holds without restriction on directions. In dimension $c=1$ one chooses an allowed sign. For this convention, \(\mathcal T_R=\{\rho\omega:R\le\rho\le2R,\ \omega\in\mathcal C\}\) for the chosen cap \(\mathcal C\). In both conventions \(|\mathcal T_R|\ge c_0R^c\), by polar integration (counting the allowed signs for \(c=1\)).

Take $h=\epsilon R^{-1/2}$ with fixed sufficiently small $\epsilon>0$. In the $u$ projection of the support neighborhood choose a maximal $h$-separated set of centers $u_i$; for the second convention this may depend on $\omega$. Its cardinality $N$ satisfies $N\le Ch^{-r}\le CR^{r/2}$ by packing disjoint small balls in a fixed bounded $r$-box. Let $\chi\ge0$ be fixed smooth compactly supported on $\mathbb R^r$, equal to one on a sufficiently large fixed ball. Define $w_i(x)=\chi(L_i(x)/h)$. By the first comparison in \eqref{eq:affine}, every graph point of the cutoff lies in a window with $w_i=1$, while every active center at any such point is within $Ch$ of its $u$ coordinate. Packing gives
\[
 1\le\sum_i w_i(x)\le C
\]
on those graph basepoints. We may choose the ambient cutoff so that the support of $\psi$, including off-graph points, has its base coordinate in this same neighborhood; then the upper overlap bound holds throughout its support. The case $r=0$ uses a single constant window.

For the first convention put $l_i=\tau\cdot A_i$, and for the second put $l_i=|\tau|A_i$ with $A_i$ the affine tangent of $H_\omega$. On each active window the error estimate in \eqref{eq:affine} gives
\begin{equation}\label{eq:phase}
 |\tau\cdot G(x)-l_i(x)|\le CRh^2\le1/12
\end{equation}
by the fixed choice of $\epsilon$. The linear parts of all $l_i$ are $O(R)$. The plates have transverse width \(O(h)\) and fixed width along the affine leaves.

\section{Fourier peaks and shell lower bounds}\label{sec:fourier}
\begin{proof}[Proof of the upper bounds in Theorem~\ref{thm:main}]
At each allowed $\tau$ define the ambient test function
\[
 F_\tau(x,y)=\psi(x,y)\sum_i w_i(x)e^{-2\pi i(\tau\cdot y-l_i(x))},
 \qquad K_\tau(\xi,\nu)=\widehat F_\tau(-\xi,-\nu).
\]
The nonnegative windows and positive measure make the real part of each active phase on the graph at least $\cos(2\pi/12)>1/2$ by \eqref{eq:phase}. Since their sum covers the cutoff, Fourier inversion yields
\begin{equation}\label{eq:pair}
 M_0/2\le\operatorname{Re}\int F_\tau\,d\mu
   =\operatorname{Re}\int K_\tau(\zeta)\widehat\mu(\zeta)\,d\zeta.
\end{equation}
The test functions are in \(C_c^\infty(\mathbb R^d)\), so Fourier inversion and Fubini apply against the finite measure.

For each window use Fourier inversion of $\chi$ in its $r$ variables:
\[
 w_i(x)=\int_{\mathbb R^r}\widehat\chi(\lambda)e^{2\pi i\lambda\cdot L_i(x)/h}\,d\lambda.
\]
After modulation by $l_i$ and $\tau$, this expresses each term of $K_\tau$ as an average of translates of the fixed reflected Schwartz function $\widehat\psi$, with centers
$(-\nabla l_i-h^{-1}(DL_i)^*\lambda,\tau)$ and coefficient modulus $|\widehat\chi(\lambda)|\,d\lambda$. The affine constants contribute only unimodular factors. Thus for every fixed $M\ge0$,
\begin{equation}\label{eq:L1}
 \|(1+|\nu-\tau|)^M K_\tau\|_1\le C_M N .
\end{equation}
Indeed the weight is centered at the normal coordinate of each translate, so the weighted Schwartz norm is independent of the tangential shift. There exists a fixed $C_*$ such that, on the shell
\[
 \mathcal A_R=\{\zeta:R/2\le|\zeta|\le C_*R\},
\]
the complement has $K_\tau$ mass $O_L(R^{-L})$ for every $L>0$. Since \(\widehat\chi,\widehat\psi\) are Schwartz, for any \(L>0\) the \(|\lambda|>R^{1/2}\) tail in all \(N\) windows has mass \(O_L(R^{-L})\) by taking \(\int_{|\lambda|>T}|\widehat\chi(\lambda)|\,d\lambda=O_A(T^{-A})\) with \(A>2L+r\); the translated \(\widehat\psi\) tails beyond radius \(R/4\) also have mass \(O_L(R^{-L})\) after summing \(N\le CR^{r/2}\) terms. On the remaining portion \(h^{-1}|\lambda|\le\epsilon^{-1}R\), so if \(|\nabla l_i|\le C_1R\), \(\|DL_i\|\le C_2\), then \(|\xi|\le(C_1+C_2\epsilon^{-1}+1/4)R\). Also \(3R/4\le|\nu|\le9R/4\). Thus all remaining points are contained in \(\mathcal A_R\) with, for instance, \(C_*=C_1+C_2\epsilon^{-1}+3\). Since $|\widehat\mu|\le\mu(\mathbb R^d)$, the contribution of the discarded part in \eqref{eq:pair} is arbitrarily small for large $R$. The $L^1$ estimate with $M=0$ therefore implies
\begin{equation}\label{eq:peak}
 \sup_{\mathcal A_R}|\widehat\mu|\ge c R^{-r/2}
\end{equation}
for every sufficiently large $R$. In particular no exponent larger than $r$ is admissible for pointwise Fourier decay.

For the integral bound set \(G_\tau=e^{2\pi i\tau\cdot y}F_\tau\). For every multi-index \(\alpha\) in the \(y\)-variables, \(\partial_y^\alpha G_\tau=(\partial_y^\alpha\psi)\sum_iw_i e^{2\pi i l_i}\), whose \(L^2\) norm is uniformly bounded by the overlap bound on the support. Take \(k=\lceil M\rceil\). The frequency-shift identity, with its actual shifted argument, is
\[ \widehat{\partial_y^\alpha G_\tau}(-\xi,-\nu+\tau)=(-2\pi i(\nu-\tau))^\alpha K_\tau(\xi,\nu). \]
Since \((1+|\nu-\tau|)^M\le C_{M,c}\sum_{|\alpha|\le k}|(\nu-\tau)^\alpha|\), Plancherel in all variables gives
\begin{equation}\label{eq:L2}
 \|(1+|\nu-\tau|)^M K_\tau\|_2\le C_M
\end{equation}
uniformly in \(R,\tau\). Interpolate \eqref{eq:L1} and \eqref{eq:L2} by H\"older for \(2<q<\infty\), with \(q'=q/(q-1)\); when \(q=2\) use \eqref{eq:L2} directly:
\[
 \|(1+|\nu-\tau|)^M K_\tau\|_{q'}\le C_M N^{1-2/q}.
\]
In fact $1/q'=(1-2/q)+ (2/q)/2$, which gives the displayed exponent. Restrict \eqref{eq:pair} to the shell, where its magnitude is bounded below by $M_0/4$. Applying H\"older's inequality with reciprocal weight on \(\widehat\mu\) yields
\[
 \int_{\mathcal A_R}|\widehat\mu(\xi,\nu)|^q
                 (1+|\nu-\tau|)^{-Mq}d\xi\,d\nu
 \ge c_q R^{r-rq/2}.
\]
The lower bound holds uniformly for each \(\tau\in\mathcal T_R\) and its left side is a measurable function of \(\tau\). Choose $Mq>c$. Integrating over $\mathcal T_R$ and using Tonelli and
$\int_{\mathbb R^c}(1+|\nu-\tau|)^{-Mq}\,d\tau<\infty$ gives
\begin{equation}\label{eq:shell}
 \int_{\mathcal A_R}|\widehat\mu|^q\ge c_q R^{c+r-rq/2}.
\end{equation}
The normal parameter volume $\gtrsim R^c$ supplies the improvement over a single peak test. Setting \(q=2/\theta\), \(d=s+c\), and multiplying by the comparable shell weight \(R^{\sigma/\theta-d}\), we obtain the shell energy lower bound
\[
 c_{\sigma,\theta}R^{(\sigma-r)/\theta-(s-r)}.
\]
For $\sigma=r+(s-r)\theta$, this is bounded below by a fixed positive number on every sufficiently large shell. Take geometrically increasing radii with ratio larger than $2C_*$ to make the shells disjoint; summing proves divergence at the endpoint and above. Together with \eqref{eq:peak}, this proves the asserted upper Fourier spectrum.
\end{proof}

\begin{proposition}[Local parameter density]\label{prop:density}
Fix one allowed direction and its leaf parameters \(u\) on a smaller graph box. Suppose \(|\widehat\mu(\zeta)|\le C(1+|\zeta|)^{-\beta/2}\). Then the localized pushforward under \(u\) satisfies
\[
 (u_*(\psi\mu))(B(u_i,h))\le C' h^\beta
\]
for all admissible centers and sufficiently small \(h>0\). In particular at \(\beta=r\) it has bounded density with respect to \(r\)-dimensional Lebesgue measure.
\end{proposition}
\begin{proof}
Fix the allowed direction \(\omega_0\), set \(R=(\epsilon/h)^2\) and \(\tau=R\omega_0\in\mathcal T_R\), and use only the window at \(u_i\):
\[
 F_{\tau,i}=\psi w_i e^{-2\pi i(\tau\cdot y-l_i(x))}.
\]
The plateau of \(\chi\) is chosen to contain all values \(L_i/h\) for \(|u-u_i|\le h\). By \eqref{eq:phase}, the real part of the phase factor is at least \(1/2\) on the graph wherever \(\psi w_i\) is supported. Hence the real part of the pairing is at least \(\tfrac12\int_{|u-u_i|\le h}\psi\,d\mu\). Its absolute Fourier pairing is bounded on \(\mathcal A_R\) by \(CR^{-\beta/2}\|K_{\tau,i}\|_1\le C'R^{-\beta/2}\) using the decay and \eqref{eq:L1} with \(N=1\). On the complement it is at most \(\|\mu\|\,O_L(R^{-L})\) for any \(L>\beta/2\), by the shell estimate for one window. This proves the ball estimate upon substitution of \(R\). At \(\beta=r\), cover by small cubes inside the coordinate box (each contained in a ball of comparable radius) and use outer regularity to deduce domination by a constant times Lebesgue measure. For \(r=0\) this means finite mass on the single parameter point.
\end{proof}

\section{Sharpness of the spectral line}\label{sec:sharp}
\begin{proof}[Proof of sharpness in Theorem~\ref{thm:main}]
For $0\le r\le s$, consider the hypersurface graph $y=|z|^2$ for $(z,v)\in\mathbb R^r\times\mathbb R^{s-r}$ on a bounded open box. Take a nonzero positive smooth product density $a(z)b(v)$ compactly supported inside the box, with empty factors interpreted as one. Its graph pushforward has transform
\[
 \widehat b(\eta)\int a(z)e^{-2\pi i(\xi\cdot z+\tau|z|^2)}\,dz .
\]
Its Hessian rank is $r$ in the stated conventions. For $|\tau|\ge1$, Fourier inversion of $a$ and the quadratic Gaussian oscillatory integral give a uniform bound $C|\tau|^{-r/2}$ for the second factor. Insert a Gaussian convergence factor in the quadratic integral and complete the square in each coordinate. Upon removing the regularization, the frequency integrand is dominated by \(C|\tau|^{-r/2}|\widehat a|\), which is integrable. If $|\xi|>C_1(1+|\tau|)$ with $C_1$ large relative to the support of $a$, the directional phase derivative along $\xi/|\xi|$ has magnitude at least $|\xi|/2$, and its second derivative is $O(|\tau|)$. For \(\phi(z)=\xi\cdot z+\tau|z|^2\) and \(e=\xi/|\xi|\), the operator \(L=-(2\pi i\,\partial_e\phi)^{-1}\partial_e\) fixes \(e^{-2\pi i\phi}\). Repeated integration by parts using \(L\) moves derivatives onto the compact amplitude and the reciprocal phase derivative; each operation gives a factor $O(|\xi|^{-1})$ since $|\tau|\lesssim|\xi|$. Thus in this region the integral is $O_L((1+|\xi|)^{-L})$ for arbitrary $L$. The $v$ transform is Schwartz.

On a dyadic full-frequency shell of radius $R\ge2$, either $|\tau|\gtrsim R$ while $|\xi|\le C_1(1+|\tau|)$, or one of the rapid-decay variables dominates (if $|\tau|\ll R$ and $|\xi|\le C_1(1+|\tau|)$, then $|\eta|\gtrsim R$). The first region has tangent frequency volume $O(R^r)$ in $\xi$ and normal length $O(R)$; integrating $|\widehat b|^q$ over all $\eta$ is finite. The other regions have arbitrarily rapid decay times polynomial shell volume, from the estimates above. Therefore
\[
 \sup_{|\zeta|\asymp R}|\widehat\mu|\le CR^{-r/2},\qquad
 \int_{|\zeta|\asymp R}|\widehat\mu|^q\le C_q R^{1+r-rq/2}.
\]
The same expressions apply at the endpoint ranks, with the absent factors equal to one. For $0<\theta\le1$, shell summation gives energy finiteness at every positive $\sigma<r+(s-r)\theta$; near the origin it is integrable for every $\sigma>0$ because the transform is bounded. At $\theta=0$ the pointwise bound achieves the rank. Theorem~\ref{thm:main} supplies matching upper bounds, proving equality of the entire spectrum.
\end{proof}

\section{The rank conventions are distinct}\label{sec:examples}
\begin{example}[Relative-nullity and scalar rank] The two ranks differ in higher codimension. For example, $G(x_1,x_2,x_3)=(x_1x_2,x_1x_3)$ has component Hessians with trivial common kernel, so the relative-nullity rank is three. Any nonzero scalar combination of its Hessians is
\[
 \begin{pmatrix}0&a&b\\a&0&0\\b&0&0\end{pmatrix},
\]
which has rank two. Both ranks are constant, but the second gives a stronger bound here.
\end{example}

\begin{example}[An exceptional normal direction] On a bounded open arc of the cubic moment curve \((t,t^2,t^3)\), the scalar second fundamental form paired with the normal perpendicular to its first and second derivatives has rank zero, although a nonzero smooth compactly supported positive parameter density has uniform Fourier decay \(O(|\zeta|^{-1/3})\). \end{example}
\begin{proof} Write $P(t)=\zeta_1t+\zeta_2t^2+\zeta_3t^3$ and $R=|\zeta|\ge1$. If the subset where $|P'|\le R^{1/3}$ in a bounded parameter interval has length $m>0$, choose three points in it with pairwise separation at least $m/5$ (discard intervals of radius $m/5$ around the first two choices). Lagrange interpolation of the quadratic polynomial $P'$ at these points bounds every coefficient by $C R^{1/3}m^{-2}$, since the bounded interval controls the numerator coefficients and the denominators are products of two separation lengths. At least one coefficient of \(P'\) has magnitude at least \(R/\sqrt{3}\), so \(m\le CR^{-1/3}\). The integral there is bounded by the amplitude supremum times this measure. On the complement, split into finitely many intervals where $P'$ is monotone and has fixed sign. One integration by parts bounds each contribution by $CR^{-1/3}$: boundary and amplitude-derivative terms use the reciprocal derivative bound, and the integral of $|P''|/|P'|^2$ on such an interval is the total variation of $1/P'$, also at most $2R^{-1/3}$. This proves the decay and positive Fourier dimension despite the exceptional normal's rank zero. \end{proof}

\section*{Declaration of AI assistance}
OpenAI's ChatGPT was used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}